\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Fb}{\overline{\mathbb{F}}_p}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\W}{\mathcal{W}}

\newcommand{\PSL}{\operatorname{PSL}}

\begin{document}
\title[Counting Wilson primes in $\F_q{[t]}$]{Counting Wilson primes in $\F_q[t]$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{27 December 2026}
\begin{abstract}
Let $q$ be a power of an odd prime $p$. By a theorem of Thakur the Wilson primes of $\F_q[t]$ are the monic
irreducible polynomials with vanishing second derivative; they are the irreducible elements of the sets $\W_d$ of
monic polynomials $a^p+tb^p$ of degree $d$, where $d=pn$ or $pn+1$ and $|\W_d|=q^{2n}$ or $q^{2n+1}$. Let $N_q(d)$
be their number. We prove:
(1) the M\"obius function on $\W_d$ is an explicit Jacobi symbol in $(a,b)$, its sum over $\W_d$ is $0$ for $n$ odd
and $\pm(q-1)q^{3n/2-1}$, resp.\ $\pm(q-1)q^{3n/2}$, for $n$ even;
(2) divisibility by squarefree moduli of degree at most $n$ is exactly equidistributed on $\W_d$, hence
$N_q(d)\le|\W_d|/(\lfloor n/2\rfloor+1)$ for all $q$ and $d$;
(3) $N_q(p)=q(q-1)/p$ and $N_q(p+1)=(q^3-q)\varphi(p+1)/(2(p+1))$, as a consequence of the known structure of
projective polynomials;
(4) for $n\ge2$ the Galois group of the generic element of $\W_d$ over $\Fb(\text{coefficients})$ is the full
symmetric group $S_d$, so that $N_q(d)=|\W_d|/d+O_{p,n}(|\W_d|\,q^{-1/2})$ as $q\to\infty$ through powers of $p$;
(5) at level two, $N_q(2p)$ is given exactly by an explicit main term plus signed counts of collinear sets of $3,\dots,p-1$ points on the plane curves $Y=X^p+\delta X^{-p}$ and $Y=X^{2p}$; in particular $N_q(6)=q^2(q-1)\bigl(q+1-(-1)^k\bigr)/6$ for $q=3^k$, and $N_q(10)=q^3(q-1)/10$ for $q=5^k$, which we deduce from an exact evaluation of the signed counts of collinear triples and quadruples through three elliptic surfaces, two of them K3 surfaces.
The asymptotic behaviour of $N_q(d)$ for fixed $q$ and $d\to\infty$ remains open; we state it as a conjecture and
give numerical data.
\end{abstract}
\maketitle

\section{Introduction and results}
Let $p$ be an odd prime and $q$ a power of $p$. For a monic irreducible $\wp\in\F_q[t]$ of degree $d$ let $F_d$ be the
product of the nonzero polynomials of degree less than $d$; then $F_d\equiv-1\pmod\wp$, and $\wp$ is a
\emph{Wilson prime} if $F_d\equiv-1\pmod{\wp^2}$. Thakur proved \cite[Theorem 2.9]{T13} that $\wp$ is a Wilson
prime if and only if $d^2\wp/dt^2=0$, i.e.\ all exponents of $\wp$ are $\equiv0$ or $1\pmod p$, and there are
infinitely many Wilson primes \cite{SSTT,T13}. In \cite[Section 7]{T24} he remarks that, under naive randomness
assumptions, the exponent $d$ in the number, of order $q^d/d$, of primes of degree $d$ becomes $2d/p$ for Wilson
primes. This note is about that count.

For $d\ge1$ let $\W_d$ be the set of monic $f\in\F_q[t]$ of degree $d$ with $f''=0$. It is empty unless $d=pn+r$
with $r\in\{0,1\}$, which we assume; then $|\W_d|=q^{2n+r}$, which is $q^{2d/p}$ for $r=0$ and $q^{2d/p+1-2/p}$ for
$r=1$. We call $n$ the \emph{level}. Let
\[ N_q(d)=\#\{f\in\W_d:\ f\text{ irreducible}\} \]
be the number of monic Wilson primes of degree $d$. Let $\chi$ be the quadratic character of $\F_q^\times$, $\mu$ the
M\"obius function of $\F_q[t]$ and $\varphi$ Euler's function (of $\F_q[t]$ or of $\mathbb Z$, according to the
argument), and $|g|=q^{\deg g}$. For $b_0\in\F_q[t]$ monic and $a\in\F_q[t]$ let $\left(\frac a{b_0}\right)$ be the Jacobi symbol, with value $1$ if $b_0=1$.

\begin{proposition}\label{P1}
{\rm(a)} Every $f\in\W_d$ can be written uniquely as $f=a^p+tb^p$ with $a,b\in\F_q[t]$; if $r=0$, $a$ is monic of degree
$n$ and $\deg b<n$; if $r=1$, $b$ is monic of degree $n$ and $\deg a\le n$. One has $f'=b^p$, and $f$ is squarefree
if and only if $\gcd(a,b)=1$. For $n\ge1$ exactly $|\W_d|/q$ elements of $\W_d$ are not squarefree.

{\rm(b)} Let $V_n$ be the space of binary forms of degree $n$ over $\F_q$ and
$\W^{\rm h}_n=\{Xb^p+Ya^p:\ a,b\in V_n\}$, a space of binary forms of degree $pn+1$ and of dimension $2n+2$. It is
stable under linear substitutions of $(X,Y)$ over $\F_q$. The forms with $b(1,0)\ne0$ are the scalar multiples of
the homogenisations of the elements of $\W_{pn+1}$; those with $b(1,0)=0\ne a(1,0)$ are the scalar multiples of $Y$
times the homogenisations of the elements of $\W_{pn}$. If $\gcd(a,b)=1$, the zeros of $Xb^p+Ya^p$ in
$\PP^1(\Fb)$ are the solutions of $P=\Fr_p(\psi(P))$, where $\psi=(-a:b)$ is a rational map of degree $n$ and
$\Fr_p$ the $p$-power Frobenius.

{\rm(c)} The number of $f\in\W_{pn+1}$ which are the product of a linear factor and an irreducible factor of degree
$pn$ is $q\,N_q(pn)$.
\end{proposition}

\begin{theorem}[M\"obius function]\label{T2}
Let $f=a^p+tb^p\in\W_d$ with $b\ne0$, $b=c\,b_0$ with $c\in\F_q^\times$ and $b_0$ monic of degree $m$. Then
\[ \mu(f)=(-1)^d\,\chi(-1)^{d(d-1)/2+dm}\,\chi(c)^d\left(\frac a{b_0}\right). \]
\end{theorem}
That the M\"obius function restricted to a set $\{r+s^p\}$ is essentially a quadratic character of $s$ is an
observation of Sawin and Shusterman \cite[Section 1.2 and Lemma 3.2]{SS}; Theorem \ref{T2} is the closed form it takes on $\W_d$.

\begin{corollary}\label{C3}
Let $n\ge1$. If $n$ is odd, $\sum_{f\in\W_{pn}}\mu(f)=\sum_{f\in\W_{pn+1}}\mu(f)=0$. If $n$ is even,
\[ \sum_{f\in\W_{pn}}\mu(f)=\chi(-1)^{n/2}(q-1)\,q^{3n/2-1},\qquad
\sum_{f\in\W_{pn+1}}\mu(f)=-\chi(-1)^{n/2}(q-1)\,q^{3n/2}. \]
\end{corollary}
So for $n$ odd exactly half of the squarefree elements of $\W_d$ have an even number of prime factors, and for $n$
even the two halves differ by a term of relative size about $q^{-n/2}$.

\begin{lemma}[Exact equidistribution]\label{L4}
Let $g\in\F_q[t]$ be monic and squarefree of degree $e\le n$. Then reduction modulo $g$ maps $\W_d$ onto
$\F_q[t]/(g)$ with
all fibres of the same size; in particular exactly $|\W_d|/q^e$ elements of $\W_d$ are divisible by $g$.
\end{lemma}

\begin{theorem}[Upper bound]\label{T5}
For every $q$ and every $d=pn+r$, \quad $N_q(d)\le\dfrac{|\W_d|}{\lfloor n/2\rfloor+1}$.
\end{theorem}
Since $\lfloor n/2\rfloor+1\ge(n+1)/2$ and $d\le p(n+1)$, this is at most $2p$ times the expected order
$|\W_d|/d$, for all $q$ and $d$.

\begin{theorem}[Level one]\label{T6}
Consider the $q^3-q$ forms $F=Xb^p+Ya^p$, up to scalars, with $a,b$ linearly independent linear forms over
$\F_q$. Each of them is squarefree, and for every partition $\lambda$ of $p+1$ exactly
$m_\lambda\,(q^3-q)/(p^3-p)$ of them have irreducible factors over $\F_q$ of degrees $\lambda$, where $m_\lambda$
is the number of elements of $\PGL_2(\F_p)$ whose cycle type on $\PP^1(\F_p)$ is $\lambda$. Consequently
\[ N_q(p)=\frac{q(q-1)}p,\qquad N_q(p+1)=\frac{(q^3-q)\,\varphi(p+1)}{2(p+1)}. \]
\end{theorem}
The dehomogenised forms are the polynomials $c_1t^{p+1}+c_2t^p-c_3t-c_4$; their roots and factorisations have been
studied by many authors, see \cite{A,BGM,B}, and irreducible polynomials of this kind are enumerated in the recent
preprint \cite{KW}, whose formulas we have not compared in detail with ours. Theorem \ref{T6} is thus in substance
contained in this literature. We include the short proof and record the consequence for Wilson primes: their
number in degree $p+1$ is $(1-q^{-2})\varphi(p+1)/2$ times $|\W_{p+1}|/(p+1)$, a factor which is close to
$2$ for $p=7,11$ and to $3$ for $p=13$.

\begin{theorem}[Higher levels]\label{T7}
Let $n\ge2$, $d=pn+r$, and let $f_{\rm gen}$ be the generic element of $\W_d$, whose $2n+r$ free coefficients are
independent indeterminates over $\Fb$, generating a field $K$. Then $\Gal(f_{\rm gen}/K)=S_d$.
\end{theorem}

\begin{corollary}\label{C8}
Let $n\ge2$ and $d=pn+r$. There is a constant $\kappa=\kappa(p,n)$ such that for every power $q$ of $p$ and every partition
$\lambda$ of $d$, the number of squarefree $f\in\W_d$ whose irreducible factors have degrees $\lambda$ differs from
$P(\lambda)\,|\W_d|$ by at most $\kappa\,|\W_d|\,q^{-1/2}$, where $P(\lambda)$ is the proportion of permutations of
cycle type $\lambda$ in $S_d$. In particular
\[ \Bigl|N_q(d)-\frac{|\W_d|}d\Bigr|\le\kappa\,|\W_d|\,q^{-1/2}. \]
\end{corollary}
Thus for $n\ge2$, $N_q(d)$ is asymptotic to $|\W_d|/d$ in the limit of large $q$. For $n=1$ the factorisation types
are governed by $\PGL_2(\F_p)$: $N_q(p)=(1-q^{-1})|\W_p|/p$, while $N_q(p+1)$ is asymptotic to
$(\varphi(p+1)/2)\,|\W_{p+1}|/(p+1)$, which is $|\W_{p+1}|/(p+1)$ only for $p=3,5$. For fixed $q$ we can only
prove Theorem \ref{T5}; the range $e\le n$ of Lemma \ref{L4} is not claimed to be optimal.

At level two and $p=3$ we can say more: the count is exact.

\begin{theorem}[Level two in characteristic $3$]\label{T9}
Let $q=3^k$. Every element of $\W_6$ is uniquely $t^6+\beta t^4+\alpha t^3+ct+\delta$ with
$(\beta,\alpha,c,\delta)\in\F_q^4$, and among the irreducible ones exactly $q^3(q-1)/6$ have $\beta\ne0$, while
exactly $q^2(q-1)/3$ (for $k$ odd), resp.\ $0$ (for $k$ even), have $\beta=0$. Hence
\[ N_q(6)=\frac{q^2(q-1)\bigl(q+1-(-1)^k\bigr)}6. \]
\end{theorem}
Thus $6N_q(6)/|\W_6|$ equals $1-q^{-1}$ for $k$ even and $(1-q^{-1})(1+2q^{-1})$ for $k$ odd. For $q=3$ the
theorem gives $15$; that $15$ of the $116$ primes of degree $6$ of $\F_3[t]$ have vanishing second derivative is
recorded by Thakur in the arXiv version (arXiv:2211.01076) of \cite{T24}. The proof (Section \ref{S9}) is elementary. It reduces to the two families $t^6+\beta t^4+\alpha t^3+\delta$ and
$t^6+ct+\delta$ (the second was studied by Bluher \cite{B03}, who shows that $x^6+x+a$ and $x^{10}+ax+1$ have the same
splitting field, gives a natural realisation of $A_6\cong\PSL_2(\F_9)$, and gives an explicit irreducibility
criterion over $\F_{3^m}$, $m$ odd; for $k$ odd, $J_q=(q-1)\,\#\{a:\ x^6+x+a\text{ irreducible}\}$ by scaling, so
the count $J_q=q(q-1)/3$ very probably follows from that criterion, and for $k$ even $J_q=0$ is immediate), uses Theorem \ref{T2} to see that in the relevant cases Frobenius always acts on the roots
as an odd permutation, and then an identity valid for odd permutations (Lemma \ref{L10}) expresses the number of
$6$-cycles through the numbers of rational roots and of pairs of roots, which are counted by elementary
geometry. The same method gives an exact formula for $N_q(2p)$ for every $p$ (Theorem \ref{T10}), involving signed
counts of collinear sets of $3,\dots,p-1$ points on two explicit plane curves; for $p=5$ it reduces the equality
$N_q(10)=q^3(q-1)/10$ to one identity (Corollary \ref{C11}), which we prove (Theorems \ref{T12} and \ref{T13}, Section \ref{S5}).

\begin{conjecture}\label{Cj}
For fixed $q$, $N_q(d)\sim|\W_d|/d$ as $d\to\infty$ with $d\equiv0,1\pmod p$.
\end{conjecture}
Numerical data are given in Section \ref{Sdata}. The four ancillary C programs (\texttt{wilson\_count.c}, \texttt{level2.c}, \texttt{slice5.c}, \texttt{slice\_types.c}) are given as source text in \texttt{anc/c\_programs.json}, one entry per file. The ancillary file \texttt{verify\_wilson\_count.py} checks, by
exhaustive enumeration on small cases, Theorems \ref{T2}, \ref{T5}, \ref{T6}, Corollary \ref{C3}, the divisibility
count of Lemma \ref{L4} and the counts in Proposition \ref{P1}(a),(c); it also checks Lemma \ref{L10} on all odd cycle types of $S_6$, $S_{10}$ and $S_{14}$, the values of
$E_1,E_2,E'_1,E'_2$ in the proof of Theorem \ref{T10} and the formulas of Theorem \ref{T10} on small cases, and
Theorem \ref{T9} for $q=3,9,27$ (Parts 5 to 7). The ancillary file \texttt{VERIF\_WILSON\_P5.py} (Python and numpy) recomputes $E_0,\dots,E_4$ for $q\le125$ and the traces and characteristic polynomials used in Section \ref{S5}; \texttt{verif\_U3\_wilson.py} (pure Python) checks Theorem \ref{T19} for $q\le125$. Some steps of Section \ref{S5} rest on finite exact computations (factorisations over $\F_5$, point counts over $\F_{5^k}$, $k\le5$), which these files redo. Nothing in this
note has been checked by a third party. Apart from the references above for level one, we have not
found the count of Wilson primes, the Galois group of Theorem \ref{T7}, the sums of Corollary \ref{C3} or the count
of Theorems \ref{T9}, \ref{T10}, \ref{T12} and \ref{T19} in the literature; this search is not exhaustive. For the part $\beta=0$ of
Theorem \ref{T9} and $k$ odd, the count very probably follows from the irreducibility criterion of \cite{B03},
whose full text we have not been able to consult.

\section{Proofs of Proposition \ref{P1}, Theorem \ref{T2} and Corollary \ref{C3}}
\begin{proof}[Proof of Proposition \ref{P1}]
(a) $f''=0$ means that $f=A(t^p)+tB(t^p)$ with polynomials $A,B$ over $\F_q$, and since $\F_q$ is perfect $A(t^p)=a^p$, $B(t^p)=b^p$
for unique $a,b$; the degree conditions express that $f$ is monic of degree $d$. Then $f'=b^p$. If $b=0$, $f=a^p$
is not squarefree (as $n\ge1$) and $\gcd(a,b)=a\ne1$. If $b\ne0$, $f$ is squarefree iff $\gcd(f,b)=1$, and
$f\equiv a^p\pmod b$, so iff $\gcd(a,b)=1$. For the count, recall $\sum_{u\ \mathrm{monic},\ \deg u=n}\varphi(u)
=q^{2n}-q^{2n-1}$ for $n\ge1$. If $r=0$, the pairs $(a,b)$ with $\gcd=1$ number $\sum_a\varphi(a)=q^{2n}(1-1/q)$.
If $r=1$, each residue class modulo $b$ contains $q$ polynomials $a$ of degree $\le n$, so the coprime pairs number
$q\sum_b\varphi(b)=q^{2n+1}(1-1/q)$.

(b) The map $(a,b)\mapsto Xb^p+Ya^p$ is additive, injective, and $\lambda(Xb^p+Ya^p)=X(\lambda^{1/p}b)^p+
Y(\lambda^{1/p}a)^p$, so $\W^{\rm h}_n$ is a subspace of dimension $2n+2$. For $u,v,w,z\in\F_q$ and $F=Xb^p+Ya^p$,
\[ F(uX+vY,wX+zY)=X\bigl(u^{1/p}b_1+w^{1/p}a_1\bigr)^p+Y\bigl(v^{1/p}b_1+z^{1/p}a_1\bigr)^p, \]
where $a_1,b_1$ are $a,b$ after the substitution; this is in $\W^{\rm h}_n$. The statements on
dehomogenisation follow from (a), since $F(t,1)=tb(t,1)^p+a(t,1)^p$ and $F(1,0)=b(1,0)^p$. If $P=(x:y)$ is a zero,
$xb(P)^p=-ya(P)^p$; as $a,b$ have no common zero this says $(x:y)=(-a(P)^p:b(P)^p)=\Fr_p(\psi(P))$.

(c) Let $T$ be the set of forms in $\W^{\rm h}_n$, up to scalars, which are the product of a linear form over $\F_q$
and an irreducible form of degree $pn$. By (b) the group $\PGL_2(\F_q)$ acts on $T$, and the map sending a form to its
zero in $\PP^1(\F_q)$ is equivariant; as the group is transitive on $\PP^1(\F_q)$, all fibres have the same size.
A form of $T$ vanishing at $\infty=(1:0)$ has $b(1,0)=0$, and $a(1,0)\ne0$ since it is squarefree; by (b) the
fibre over $\infty$ is in bijection with the irreducible elements of $\W_{pn}$, and the union of the other $q$
fibres with the elements of $\W_{pn+1}$ of the stated shape.
\end{proof}

\begin{proof}[Proof of Theorem \ref{T2}]
If $\gcd(a,b)\ne1$ both sides vanish. Otherwise $f$ is squarefree; let $\rho$ be the number of its irreducible
factors. By the theorem of Pellet and Stickelberger \cite[Corollary 1]{Sw}, $\chi(\disc f)=(-1)^{d-\rho}$, so
$\mu(f)=(-1)^d\chi(\disc f)$. Let $\theta_1,\dots,\theta_d$ be the roots of $f$ and $\beta_1,\dots,\beta_m$ those
of $b_0$. Then
\[ \disc f=(-1)^{d(d-1)/2}\prod_if'(\theta_i)=(-1)^{d(d-1)/2}\Bigl(\prod_ib(\theta_i)\Bigr)^p,\qquad
\prod_ib(\theta_i)=(-1)^{dm}c^d\prod_jf(\beta_j), \]
and $f(\beta_j)=a(\beta_j)^p$. As $p$ is odd, $\chi(x^p)=\chi(x)$, whence
\[ \chi(\disc f)=\chi(-1)^{d(d-1)/2+dm}\,\chi(c)^d\,\chi\Bigl(\prod_ja(\beta_j)\Bigr). \]
Finally
$\chi\bigl(\prod_{b_0(\beta)=0}a(\beta)\bigr)=\left(\frac a{b_0}\right)$: both sides are multiplicative in $b_0$,
and for $b_0$ irreducible of degree $e$ with root $\beta$,
\[ \left(\frac a{b_0}\right)=a(\beta)^{(q^e-1)/2}=\chi\bigl(a(\beta)^{(q^e-1)/(q-1)}\bigr), \]
the exponent $(q^e-1)/(q-1)$ giving the norm to $\F_q$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{C3}]
For $b_0$ monic of degree $m$, $\sum_{a\bmod b_0}\left(\frac a{b_0}\right)$ is $\varphi(b_0)$ if $b_0$ is a square
and $0$ otherwise. Also $\varphi(u^2)=|u|\varphi(u)$, so $\sum_{\deg u=j}\varphi(u^2)=q^{3j}(1-1/q)$ for $j\ge1$.

Let $d=pn$. Here $a$ runs over the monic polynomials of degree $n>m$, which cover each class modulo $b_0$ exactly
$q^{n-m}$ times, and $c$ over $\F_q^\times$, with $\sum_c\chi(c)^d=0$ for $d$ odd and $q-1$ for $d$ even. For $n$
odd the sum is $0$. For $n$ even only squares $b_0=u^2$, $m=2j\le n-2$, contribute, and with
$d(d-1)/2\equiv n/2\pmod2$ the sum is
\[ \chi(-1)^{n/2}(q-1)\Bigl(q^n+\sum_{j=1}^{n/2-1}q^{n-2j}q^{3j}(1-q^{-1})\Bigr)=\chi(-1)^{n/2}(q-1)\,q^{3n/2-1}. \]
Let $d=pn+1$. Here $c=1$, $m=n$, and $a$ runs over all polynomials of degree $\le n$, covering each class modulo
$b$ exactly $q$ times. Only squares $b=u^2$ contribute, so the sum is $0$ for $n$ odd; for $n=2j$ the sign is
$(-1)^d\chi(-1)^{d(d-1)/2+dn}=-\chi(-1)^{j}$ and the sum is $-\chi(-1)^{j}\,q\cdot q^{3j}(1-q^{-1})$.
\end{proof}

\section{Proofs of Lemma \ref{L4} and Theorem \ref{T5}}
\begin{proof}[Proof of Lemma \ref{L4}]
Write $f=A(s)+tB(s)$ with $s=t^p$. The ring $Q=\F_q[t]/(g)$ is a product of finite fields, on which $x\mapsto x^p$
is bijective; hence the image $\sigma$ of $t^p$ generates $Q$ as an $\F_q$-algebra: in each factor $\F_{q^{e_i}}$
the image $\theta_i^p$ of $\sigma$ generates the same field as $\theta_i$, and $\theta_i^p,\theta_j^p$ are conjugate
over $\F_q$ only if $\theta_i,\theta_j$ are. So $1,\sigma,\dots,\sigma^{e-1}$ is an $\F_q$-basis of $Q$. In both
cases $r=0,1$ the coefficients of $1,s,\dots,s^{n-1}$ in $A$ are free, and $e\le n$; for fixed values of all other
coefficients, $f\bmod g$ therefore runs over each class equally often.
\end{proof}

\begin{proof}[Proof of Theorem \ref{T5}]
Let $z=\lfloor n/2\rfloor$ and let $\mathcal D$ be the set of monic squarefree $g$ with $\deg g\le z$. For real
numbers $(\lambda_g)_{g\in\mathcal D}$ with $\lambda_1=1$, every irreducible $f$ of degree $d>z$ satisfies
$\sum_{g\mid f}\lambda_g=1$. Hence, by Lemma \ref{L4} applied to the moduli $[g_1,g_2]$, of degree $\le2z\le n$,
\[ N_q(d)\le\sum_{f\in\W_d}\Bigl(\sum_{g\mid f,\ g\in\mathcal D}\lambda_g\Bigr)^2
=|\W_d|\sum_{g_1,g_2\in\mathcal D}\frac{\lambda_{g_1}\lambda_{g_2}}{|[g_1,g_2]|}. \]
With $y_h=\sum_{h\mid g}\lambda_g/|g|$ the quadratic form equals $\sum_{h\in\mathcal D}\varphi(h)y_h^2$ (use
$|(g_1,g_2)|=\sum_{h\mid(g_1,g_2)}\varphi(h)$), and $\lambda_1=\sum_h\mu(h)y_h$. Choosing
$y_h=\mu(h)/(\varphi(h)G)$ with $G=\sum_{h\in\mathcal D}1/\varphi(h)$ gives $\lambda_1=1$ and the value $1/G$.
Finally $1/\varphi(h)=\sum_{m}1/|m|$ over the monic $m$ with radical $h$, so
$G\ge\sum_{\deg m\le z}1/|m|=z+1$.
\end{proof}

\section{Proof of Theorem \ref{T6}}
Let $F=Xb^p+Ya^p$ with $a,b$ independent linear forms, and $M=(-a:b)\in\PGL_2(\F_q)$, so that the zeros of $F$ are
the $P$ with $P=\Fr_p(M(P))$ (Proposition \ref{P1}(b)). Put $\mathcal N=\Fr_p(M)\in\PGL_2(\F_q)$; then
$M\mapsto\mathcal N$ is a bijection of $\PGL_2(\F_q)$ and the equation reads $P=\mathcal N\,\Fr_p(P)$. By Lang's
theorem \cite{L56} there is $g\in\PGL_2(\Fb)$ with $g=\mathcal N\,\Fr_p(g)$, unique up to
$g\mapsto gh$, $h\in\PGL_2(\F_p)$. For $x\in\PP^1(\F_p)$ the point $P=g(x)$ satisfies
$\mathcal N\Fr_p(P)=\mathcal N\Fr_p(g)(x)=P$; these are $p+1$ distinct zeros of the form $F$ of degree $p+1$, so $F$
is squarefree and its zero set is $g(\PP^1(\F_p))$. Let $\Fr_q$ be the $q$-power Frobenius and
$\gamma=g^{-1}\Fr_q(g)$. As $\mathcal N$ is fixed by $\Fr_q$,
$\Fr_p(\gamma)=(\mathcal N^{-1}g)^{-1}\Fr_q(\mathcal N^{-1}g)=\gamma$, so $\gamma\in\PGL_2(\F_p)$, and
$\Fr_q(g(x))=g(\gamma x)$: the degrees of the irreducible factors of $F$ over $\F_q$ are the cycle lengths of
$\gamma$ on $\PP^1(\F_p)$. Replacing $g$ by $gh$ replaces $\gamma$ by $h^{-1}\gamma h$ (here $\F_p\subset\F_q$ is
used), so the class of $\gamma$ depends only on $F$.

Let $\mathcal X=\{g\in\PGL_2(\Fb):\ g^{-1}\Fr_q(g)\in\PGL_2(\F_p)\}$. For any $g$, with
$\mathcal N=g\Fr_p(g)^{-1}$ and $\gamma=g^{-1}\Fr_q(g)$, one has
$\Fr_q(\mathcal N)=g\,\gamma\Fr_p(\gamma)^{-1}\Fr_p(g)^{-1}$; so $g\in\mathcal X$ if and only if
$g\Fr_p(g)^{-1}\in\PGL_2(\F_q)$. The map $g\mapsto g\Fr_p(g)^{-1}$ from $\mathcal
X$ to $\PGL_2(\F_q)$ is onto (Lang's theorem for $\Fr_p$) with fibres of size $|\PGL_2(\F_p)|$, on which the class
of $\gamma$ is constant, and by Lang's theorem for $\Fr_q$ the map
$g\mapsto g^{-1}\Fr_q(g)$ from $\mathcal X$ to $\PGL_2(\F_p)$ is onto with fibres of size $|\PGL_2(\F_q)|$. Counting
the $g\in\mathcal X$ with $g^{-1}\Fr_q(g)\in C$ in two ways gives the number $|C|\,|\PGL_2(\F_q)|/|\PGL_2(\F_p)|$
of $\mathcal N$, hence of $F$, with $\gamma$ in $C$; summing over the classes of cycle type $\lambda$ gives the first
statement.

An element of $\PGL_2(\F_p)$ acts on $\PP^1(\F_p)$ as a $(p+1)$-cycle if and only if it generates a non-split
torus; there are $p(p-1)/2$ such tori, cyclic of order $p+1$ and meeting pairwise trivially, hence
$\varphi(p+1)p(p-1)/2$ such elements, a proportion $\varphi(p+1)/(2(p+1))$. An irreducible $F$ has no zero at
infinity, so it corresponds to an irreducible element of $\W_{p+1}$; this gives $N_q(p+1)$. The elements with cycle
type $(1,p)$ are the $p^2-1$ nontrivial unipotent ones, so $(q^3-q)/p$ forms are the product of a linear form and
an irreducible form of degree $p$, and Proposition \ref{P1}(c) (or rather its proof) gives
$N_q(p)=(q^3-q)/(p(q+1))$.
\qed

\section{Proofs of Theorem \ref{T7} and Corollary \ref{C8}}
Let $k$ be $\Fb$ and write the generic element as
$f=f_{\rm gen}=A(t^p)+tB(t^p)$, $A(s)=\sum\alpha_is^i$, $B(s)=\sum\beta_is^i$, with the normalisations of
Proposition \ref{P1}(a) ($\alpha_n=1$, $\deg B<n$ if $r=0$; $\beta_n=1$, $\deg A\le n$ if $r=1$), and
$K=k(\alpha,\beta)$. Let $G=\Gal(f/K)\subset S_d$.

\emph{Step 1: $G$ is doubly transitive.} The polynomial $f$ is of degree one in $\alpha_0$ with coefficient $1$,
hence irreducible in $k(\alpha_{i>0},\beta)[\alpha_0,t]$ and, by Gauss's lemma, in $K[t]$; so $G$ is transitive.
Let $\theta$ be a root of $f$. Then $K(\theta)=k(\theta,\alpha_{i>0},\beta)$, the relation $f(\theta)=0$ expressing
$\alpha_0$. One finds
\[ f(t+\theta)=\tilde A(t^p)+t\tilde B(t^p),\qquad\tilde B(s)=B(s+\theta^p),\quad
\tilde A(s)=A(s+\theta^p)-A(\theta^p)+\theta\bigl(B(s+\theta^p)-B(\theta^p)\bigr), \]
so that $h(t)=f(t+\theta)/t=\tilde A(t^p)/t+\tilde B(t^p)$ has the form $h=\beta_0+h_1(t)$ with $h_1$ a polynomial
in $t$ over $k[\theta,\alpha_{i>0},\beta_{i>0}]$ (as $n\ge1$, $\beta_0$ is a free coefficient in both cases). As
before $h$ is irreducible over $K(\theta)$. So the stabiliser of $\theta$ is transitive on the other roots.

\emph{Step 2: $G$ contains a $p$-cycle.} Choose $G_0\in\W_{d-p}$ with coefficients in $k$, squarefree with
$G_0(0)\ne0$: for instance $G_0=t^{d-p}+1$ if $r=1$ and $G_0=t^{d-p}+t+1$ if $r=0$ (their derivatives are
$t^{d-p-1}$ and $1$). Let $\tau$ be an indeterminate and $f_\tau=t^pG_0(t)+\tau\in\W_d$ over $k[\tau]$; it is obtained from
$f_{\rm gen}$ by specialising all coefficients except $\alpha_0$, and it is separable, because
$f_\tau'=t^pG_0'(t)$ vanishes only at $t=0$ for these $G_0$, where $f_\tau=\tau\ne0$. Hence $\Gal(f_\tau/k(\tau))$ is isomorphic to a subgroup of
$G$, compatibly with the action on the roots \cite[Chapter VII, \S2]{La}. Over the complete field $k((\tau))$, by Hensel's lemma $f_\tau=g_\tau h_\tau$ with
$g_\tau\equiv t^p$, $h_\tau\equiv G_0\pmod\tau$. Since $G_0$ is squarefree, $h_\tau$ splits into distinct linear factors
over $k((\tau))$. Since $g_\tau(0)h_\tau(0)=\tau$ and $h_\tau(0)$ is a unit, $g_\tau$ is an Eisenstein polynomial of
degree $p$, hence irreducible; its Galois group over $k((\tau))$ is a transitive subgroup of $S_p$ and contains an element of order $p$.
This gives an element of $\Gal(f_\tau/k(\tau))$ which permutes $p$ roots cyclically and fixes the $d-p$ others.

\emph{Step 3: conclusion.} A doubly transitive group is primitive, and $p\le d-3$ because $n\ge2$. By Jordan's
theorem \cite[Theorem 13.9]{Wi} a primitive group of degree $d$ containing a cycle of prime length $p\le d-3$
contains the alternating group. Finally $G\not\subset A_d$. The computation in the proof of Theorem \ref{T2} gives
$\disc f=\pm\lc(B)^{d}R^p$ with $R=\prod_{B_0(\sigma)=0}A(\sigma)\in K$, $B_0=B/\lc(B)$, the product being over
the $\deg B$ roots of $B_0$ (which is $n$ if $r=1$ and $n-1\ge1$ if $r=0$). Let $\Omega$ be an algebraic closure of
$k(\alpha_{i>0},\beta)$ and $A_1=A-\alpha_0$. In $\Omega[\alpha_0]$,
$R=\prod_\sigma(\alpha_0+A_1(\sigma))$, and the values $A_1(\sigma)$ are pairwise distinct, because the roots
$\sigma$ of the generic $B_0$ are distinct and $A_1(\sigma)-A_1(\sigma')$ is a polynomial of degree one in the
free coefficient $\alpha_1$ (as $n\ge2$, $\alpha_1$ is free in both cases). So
$R$ has a simple root and is not a square in $\Omega(\alpha_0)$; as $\pm\lc(B)^d$ is a square in $\Omega$ and $p$ is
odd, $\disc f$ is not a square in $K\subset\Omega(\alpha_0)$. Hence $G=S_d$. \qed

\begin{proof}[Proof of Corollary \ref{C8}]
The polynomial $f_{\rm gen}$ has coefficients in $\F_p[\alpha,\beta]$, is monic and separable in $t$, and by
Theorem \ref{T7} its Galois group over $\F_q(\alpha,\beta)$ is $S_d$ for every $q$, with $\F_q$ algebraically closed
in the splitting field. The explicit Chebotarev theorem \cite[Theorem 3.1]{ABR} gives, for every conjugacy class
$C$ of $S_d$, the number of specialisations in $\F_q^{2n+r}$ with Frobenius class $C$ as
$|C|q^{2n+r}/d!+O(q^{2n+r-1/2})$, the constant depending only on the number of variables and the total degree of
$f_{\rm gen}$; for squarefree specialisations the Frobenius class is the factorisation type.
\end{proof}

\section{Level two: a formula for every $p$, and the proof of Theorem \ref{T9}}\label{S9}
Throughout this section $d=2p$. For a squarefree monic $f\in\F_q[t]$ of degree $2p$ let $g_f$ be the permutation
induced by the $q$-power Frobenius on its roots, and for $0\le j\le 2p$ put
\[ e_j(f)=\sum_{A}\operatorname{sgn}\bigl(g_f|_A\bigr), \]
the sum over the $g_f$-stable sets $A$ of $j$ roots; thus $\sum_je_j(f)t^j=\prod_{c}\bigl(1-(-t)^{|c|}\bigr)$, the
product over the cycles $c$ of $g_f$, and $e_j(f)$ is the trace of $g_f$ on the $j$-th exterior power of the
permutation representation. The identity of Lemma \ref{L10} below is, before the folding by $e_{2p-i}=-e_i$, the classical fact that the
alternating sum of the hook characters $\chi^{(n-k,1^k)}$ is $n$ on $n$-cycles and $0$ elsewhere (see e.g.\
\cite{FH}, \S3.2 and \cite{Mac}, Ch.~I). Concretely, $e_0=1$, $e_1(f)$ is the number of roots of $f$ in $\F_q$, and
$e_2(f)=\binom{e_1(f)}2-n_2(f)$, where $n_2(f)$ is the number of irreducible quadratic factors of $f$.

\begin{lemma}\label{L10}
Let $g\in S_{2p}$ be an odd permutation. Then
\[ 2p\cdot[\,g\text{ is a $2p$-cycle}\,]=2\sum_{j=0}^{p-1}(-1)^j(p-j)\,e_j(g). \]
\end{lemma}
\begin{proof}
Let $D(t)=\sum_je_j(g)t^j=\prod_c(1-(-t)^{|c|})$ and $D(t)/(1+t)=\sum_kc_kt^k$, so that
$c_k=\sum_{i\le k}(-1)^{k-i}e_i$. Putting $u=-t$, $D/(1+t)=\prod_c(1-u^{|c|})/(1-u)$ takes at $u=1$ the value $2p$
if $g$ has a single cycle and $0$ otherwise; hence
$2p\,[g\text{ is a $2p$-cycle}]=\sum_k(-1)^kc_k=\sum_{i=0}^{2p-1}(2p-i)(-1)^ie_i$. Exterior powers of the
permutation representation, which is real with determinant $\operatorname{sgn}$, satisfy
$e_{2p-i}=\operatorname{sgn}(g)e_i=-e_i$; in particular $e_p=0$. Grouping $i$ with $2p-i$ for $1\le i\le p-1$ gives
$(2p-i)(-1)^ie_i+i(-1)^{2p-i}e_{2p-i}=(2p-i)(-1)^ie_i-i(-1)^ie_i=(2p-2i)(-1)^ie_i$, and the term $i=0$ is $2p$.
\end{proof}

\begin{lemma}\label{L11}
Every $f\in\W_{2p}$ is $t^{2p}+\beta t^{p+1}+\alpha t^p+ct+\delta$ with $(\beta,\alpha,c,\delta)\in\F_q^4$
arbitrary. Let $I_q$ be the number of irreducible $t^{2p}+\beta t^{p+1}+\alpha t^p+\delta$ with $\beta\ne0$, and
$J_q$ the number of irreducible $t^{2p}+ct+\delta$ with $c\ne0$. Then $N_q(2p)=q\,(I_q+J_q)$.
\end{lemma}
\begin{proof}
By Proposition \ref{P1}(a), $f=a^p+tb^p$ with $a=t^2+a_1t+a_0$, $b=b_1t+b_0$, so $\beta=b_1^p$, $\alpha=a_1^p$,
$c=b_0^p$, $\delta=a_0^p$, and the $p$-th power map is bijective on $\F_q$. For $s\in\F_q$,
$(t+s)^{2p}=t^{2p}+2s^pt^p+s^{2p}$, $(t+s)^{p+1}=t^{p+1}+st^p+s^pt+s^{p+1}$ and $(t+s)^p=t^p+s^p$, so in $f(t+s)$ the
coefficient of $t^{p+1}$ is still $\beta$, that of $t$ is $c+\beta s^p$ and that of $t^p$ is
$\alpha+2s^p+\beta s$. If $\beta\ne0$ the coefficient of $t$ determines $s$, and if $\beta=0$ the coefficient of
$t^p$ does. So the $q$ translates of $f$ are distinct, translation preserves irreducibility, and exactly one
translate has $c=0$ (if $\beta\ne0$), resp.\ $\alpha=0$ (if $\beta=0$). Finally $t^{2p}+\delta=(t^2+\delta^{1/p})^p$
is reducible.
\end{proof}

For $\delta\in\F_q^\times$ let $S_q(\delta)$ be the number of $(\beta,\alpha)\in\F_q^\times\times\F_q$ with
$t^{2p}+\beta t^{p+1}+\alpha t^p+\delta$ irreducible, so that $I_q=\sum_{\delta\ne0}S_q(\delta)$. For $j\ge0$ let
\[ E_j(\delta)=\sum_{\beta\ne0,\ \alpha}e_j\bigl(t^{2p}+\beta t^{p+1}+\alpha t^p+\delta\bigr),\qquad
E'_j=\sum_{c\ne0,\ \delta}e_j\bigl(t^{2p}+ct+\delta\bigr). \]

\begin{theorem}\label{T10}
Let $q$ be a power of the odd prime $p$ and $\chi$ the quadratic character of $\F_q^\times$.
\begin{enumerate}
\item[(a)] If $\chi(-\delta)=1$ then $S_q(\delta)=0$. If $\chi(-\delta)=-1$ then
\[ S_q(\delta)=\frac1p\Bigl(q^2+p-3+\sum_{j=3}^{p-1}(-1)^j(p-j)\,E_j(\delta)\Bigr). \]
\item[(b)] If $\chi(-1)=1$ then $J_q=0$. If $\chi(-1)=-1$ then
\[ J_q=\frac1p\Bigl(q(q-1)+\sum_{j=3}^{p-1}(-1)^j(p-j)\,E'_j\Bigr). \]
\end{enumerate}
\end{theorem}
For $p=3$ the sums over $j$ are empty, and Theorem \ref{T9} follows at once (see below). For $p\ge5$ the numbers
$E_j(\delta)$, $3\le j\le p-1$, are signed counts of $\F_q$-rational sets of $j$ collinear points on a fixed plane
curve (see the proof); we do not know them in general.

\begin{proof}
(a) Let $f=t^{2p}+\beta t^{p+1}+\alpha t^p+\delta$ with $\beta\ne0\ne\delta$. In the notation of Theorem \ref{T2},
$b=b_1t$ with $b_1^p=\beta$, so the scalar of Theorem \ref{T2} is $b_1$, $b_0=t$, $m=1$, and $\left(\frac a t\right)=\chi(a_0)=\chi(\delta)$ since
$a_0^p=\delta$ and $p$ is odd. As $p(2p-1)$ is odd and $2p$ even, Theorem \ref{T2} gives $\mu(f)=\chi(-\delta)$.
Moreover $f$ is squarefree, by Proposition \ref{P1}(a), since $\gcd(a,t)=1$. If $\chi(-\delta)=1$, $f$ has an
even number of irreducible factors and is reducible. Let now $\chi(-\delta)=-1$. Then every member $f$ of the
slice has $\mu(f)=-1$, i.e.\ $g_f$ is odd (a permutation with $r$ cycles on $2p$ points has sign $(-1)^{2p-r}$),
and by Lemma \ref{L10}, summing over the $q(q-1)$ members,
\[ p\,S_q(\delta)=p\,q(q-1)-(p-1)E_1(\delta)+(p-2)E_2(\delta)+\sum_{j=3}^{p-1}(-1)^j(p-j)E_j(\delta). \]
Put $\gamma(x)=x^p+\delta x^{-p}$ for $x\ne0$ and $\Gamma=\{(x,\gamma(x))\}$. Since $f(x)=x^p\bigl(\gamma(x)+\beta
x+\alpha\bigr)$, the roots of $f$ are the abscissae of the points of $\Gamma$ on the line $L_{\beta,\alpha}:\
Y=-\beta X-\alpha$, and $(\beta,\alpha)\mapsto L_{\beta,\alpha}$ is a bijection from the slice onto the
non-vertical, non-horizontal lines defined over $\F_q$. For $x\ne y$ the slope of the line through $(x,\gamma(x))$
and $(y,\gamma(y))$ is
\[ \frac{\gamma(x)-\gamma(y)}{x-y}=(x-y)^{p-1}\Bigl(1-\frac{\delta}{(xy)^p}\Bigr), \]
because $x^p-y^p=(x-y)^p$ and $x^{-p}-y^{-p}=(x^{-1}-y^{-1})^p$; it vanishes exactly when $xy=\epsilon$, where
$\epsilon\in\F_q$ is the $p$-th root of $\delta$. Now $E_1(\delta)$ counts the pairs (member, root in $\F_q$), i.e.\
the pairs $(x,L)$ with $x\in\F_q^\times$ and $L$ a line through $(x,\gamma(x))$ that is neither vertical nor
horizontal: $E_1(\delta)=(q-1)^2$. Next, $E_2(\delta)$ is the number of unordered pairs of roots in $\F_q$ of a
member minus the number of pairs of conjugate roots in $\F_{q^2}\smallsetminus\F_q$ of a member. A Frobenius-stable pair of distinct
points of $\Gamma$ lies on exactly one line, defined over $\F_q$, which is not vertical and is a member exactly when $xy\ne\epsilon$. Let
$s=\#\{x\in\F_q:x^2=\epsilon\}\in\{0,2\}$. The pairs $\{x,y\}\subset\F_q^\times$, $x\ne y$, with $xy=\epsilon$ number
$(q-1-s)/2$; the pairs $\{x,x^q\}$, $x\in\F_{q^2}\smallsetminus\F_q$, with $x^{q+1}=\epsilon$ number $(q+1-s)/2$. So
\[ E_2(\delta)=\binom{q-1}2-\frac{q-1-s}2-\Bigl(\frac{q^2-q}2-\frac{q+1-s}2\Bigr)=-(q-2). \]
Substituting, $p\,q(q-1)-(p-1)(q-1)^2-(p-2)(q-2)=q^2+p-3$. For $j\ge3$ a set of $j$ points of $\Gamma$ lies on at
most one line, which is then automatically a member (a horizontal line meets $\Gamma$ in two points only, each with
multiplicity $p$), so $E_j(\delta)$ is the signed number of $\F_q$-rational sets of $j$ collinear points of
$\Gamma$.

(b) Let $f=t^{2p}+ct+\delta$, $c\ne0$. Here $b$ is a non-zero constant, so in Theorem \ref{T2} $b_0=1$, $m=0$, and Theorem \ref{T2} gives
$\mu(f)=\chi(-1)$; $f$ is squarefree since $f'=c$. If $\chi(-1)=1$ no member is irreducible. If $\chi(-1)=-1$,
Lemma \ref{L10} applies to the $q(q-1)$ members. The roots are the abscissae of the points of
$\Gamma'=\{(x,x^{2p})\}$ on $Y=-cX-\delta$; every point $x\in\F_q$ lies on $q-1$ members, so $E'_1=q(q-1)$. The
slope through $(x,x^{2p})$ and $(y,y^{2p})$ is $(x^2-y^2)^p/(x-y)=(x-y)^{p-1}(x+y)^p$, which vanishes exactly when
$y=-x$. The pairs $\{x,-x\}$ with $x\in\F_q^\times$ number $(q-1)/2$, and so do the pairs $\{x,x^q\}$ with
$x^q=-x$, $x\ne0$ (the solutions of $x^{q-1}=-1$, none of which is in $\F_q$). So
$E'_2=\binom q2-\frac{q-1}2-\bigl(\frac{q^2-q}2-\frac{q-1}2\bigr)=0$. As in (a), a horizontal line $Y=k$ meets
$\Gamma'$ where $(x^2-k^{1/p})^p=0$, i.e.\ in at most two points, so for $j\ge3$ every $\F_q$-rational set of $j$
collinear points of $\Gamma'$ lies on exactly one member, and $E'_j$ is the signed number of such sets. Finally
$p\,J_q=p\,q(q-1)-(p-1)q(q-1)+\sum_{j\ge3}(\dots)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{T9}]
Let $p=3$, $q=3^k$, so $\chi(-1)=(-1)^k$. By Theorem \ref{T10}(a), $S_q(\delta)=q^2/3$ for the $(q-1)/2$ values of
$\delta$ with $\chi(-\delta)=-1$ and $0$ otherwise, so $I_q=q^2(q-1)/6$; by Theorem \ref{T10}(b), $J_q=q(q-1)/3$ for
$k$ odd and $0$ for $k$ even. Lemma \ref{L11} gives the count of irreducible elements with $\beta\ne0$, resp.\
$\beta=0$, as $qI_q$, resp.\ $qJ_q$, and $N_q(6)=q(I_q+J_q)$.
\end{proof}

\subsection{The case $p=5$}
Here $q=5^k\equiv1\pmod4$, so $J_q=0$, and $\chi(-\delta)=\chi(\delta)$. The map $\lambda\mapsto\lambda^{10}$ has
image the squares of $\F_q^\times$ (as $5\nmid q-1$), and $t\mapsto\lambda t$ maps the slice of $\delta$ onto that of
$\delta\lambda^{-10}$, preserving irreducibility and conjugating the permutations $g_f$ (the roots are divided by $\lambda$); so $S_q(\delta)$ and the $E_j(\delta)$
depend only on the class of $\delta$ modulo squares. Theorem \ref{T10} therefore gives:

\begin{corollary}\label{C11}
Let $q=5^k$ and $\nu$ a non-square of $\F_q$. Then
\[ N_q(10)=\frac{q^3(q-1)}{10}+\frac{q(q-1)}{10}\bigl(E_4(\nu)-2E_3(\nu)+2\bigr). \]
\end{corollary}

\begin{theorem}\label{T12}
For $q=5^k$ and $\nu$ a non-square of $\F_q$, $E_4(\nu)-2E_3(\nu)=-2$. Consequently
\[ N_q(10)=\frac{q^3(q-1)}{10}\qquad(q=5^k). \]
\end{theorem}
Theorem \ref{T12} follows from Corollary \ref{C11} and from the following more precise statement, proved in Section \ref{S5}.

\begin{theorem}\label{T13}
Let $q=5^k$, $\eta=(-1)^k$, $\pi=1+2\sqrt{-6}$ and $a_k=\pi^k+\bar\pi^k$ (so $a_k=2,-46,-142,866,5282,-11086$ for $k=1,\dots,6$). For every $k\ge1$:
\begin{align*}\nu\text{ non-square: }&E_3(\nu)=2-a_k,\quad E_4(\nu)=2-2a_k;\\ \nu\text{ square: }&E_3(\nu)=2+a_k,\quad E_4(\nu)=2+2a_k+2\eta.\end{align*}
\end{theorem}
The number $a_k$ is the trace of the $q^2$-power Frobenius on the elliptic curve $E:\ y^2=x^3+(4w+3)x+2w$ over $\F_{25}$, where $w^2+w+2=0$; $E$ has $24$ points over $\F_{25}$ and complex multiplication by $\mathbb Z[\sqrt{-6}]$.

We had first checked $E_4(\nu)-2E_3(\nu)=-2$ for $q=5,25,125,625,3125$, where $(E_3,E_4)=(0,-2)$, $(48,94)$, $(144,286)$,
$(-864,-1730)$, $(-5280,-10562)$ (computed by the ancillary program \texttt{slice\_types.c});
for $q=3125$ also $S_q(\nu)=q^2/5$ by a separate count (see the Remark in Section \ref{Sdata}).

\section{Proof of Theorem \ref{T13}}\label{S5}
Throughout, $q=5^k$, $\eta=(-1)^k=\chi(2)=\chi(3)$ and $\chi(-1)=1$. For $\delta\in\F_q^\times$ the members of the slice are $f=t^{10}+\beta t^6+\alpha t^5+\delta$, $\beta\ne0$; they are squarefree since $f'=\beta t^5$ and $f(0)=\delta\ne0$. By the theorem of Pellet and Stickelberger \cite{Sw}, the sign of $g_f$ on a stable set of roots is $\chi(\disc g)$, where $g$ is the corresponding monic divisor; hence
\[ E_j(\delta)=\sum_{\deg g=j}\chi(\disc g)\cdot\#\{(\beta,\alpha)\in\F_q^\times\times\F_q:\ g\mid t^{10}+\beta t^6+\alpha t^5+\delta\}. \]
Put $T_j^1=\sum_{\delta\ne0}E_j(\delta)$ and $T_j^\chi=\sum_{\delta\ne0}\chi(\delta)E_j(\delta)$. Since $E_j(\delta)$ depends only on the class of $\delta$ modulo squares, Theorem \ref{T13} is equivalent to the four identities
\[ T_3^\chi=(q-1)a_k,\qquad T_3^1=2(q-1),\qquad T_4^\chi=(q-1)(2a_k+\eta),\qquad T_4^1=(q-1)(2+\eta). \tag{R}\]
In these sums $\delta$ is a function of $g$ (when it exists), and we sum over the coefficients $e=(e_1,\dots,e_j)$ of $g=t^j-e_1t^{j-1}+\dots+(-1)^je_j$. The substitution $e_i\mapsto c^ie_i$ ($c\in\F_q^\times$) preserves all the characters used below (they have even weight), so a sum over $\F_q^j$ equals $(q-1)$ times the slice $e_1=1$ plus the slice $e_1=0$.

\noindent\textbf{Constants.} $E_0/\F_5$: $y^2=x^3+x$, with trace $a_E(k)$ over $\F_{5^k}$ ($2,-6,-22,-14,82$). $S_Q=\sum_{t\in\F_q}\chi((t^2-2)(t+3)(t-1))$ ($3,-7,3,13,-77$). $a_L$: trace of the supersingular curve $\eta_0^2=2(y+3)(y^2+2y+4)$, i.e.\ $a_L=0$ for $k$ odd and $2(-5)^{k/2}$ for $k$ even.

\subsection{The cubic block}
For a cubic $g$ with distinct roots $x_1,x_2,x_3$, Cramer's rule gives, modulo $5$,
\[ \beta\,s_{440}=-V^4,\qquad \delta\,s_{440}=-e_3^5h_3, \]
where $V=\prod_{i<j}(x_i-x_j)$, $h_3=e_1^3-2e_1e_2+e_3$ and $s_{440}=e_1^2e_3^2+2e_1e_2^2e_3+e_2^4+2e_2e_3^2$; if $s_{440}=0$ there is no solution, and $\beta\ne0$ is automatic. With $\disc g=e_1^3e_3+e_1^2e_2^2-2e_1e_2e_3+e_2^3-2e_3^2$:
\[ T_3^\chi=\sum_{e\in\F_q^3}\chi(G_3),\quad G_3=-\disc g\cdot e_3h_3s_{440};\qquad T_3^1=\sum_{e}\chi(\disc g)\,[e_3h_3s_{440}\ne0]. \]

\begin{proposition}\label{P14} $T_3^1=2(q-1)$.\end{proposition}
\begin{proof} \emph{Slice $e_1=1$.} As a quadratic in $e_3$, $\disc g$ has discriminant $3(e_2-2)^3$, so $\sum_{\F_q^2}\chi(\disc g)=0$. Remove the line $e_3=0$ (sum $-1$), the line $h_3=0$, on which $\disc g=(e_2-2)^3$ (sum $0$, overlap at $(3,0)$), and the curve $s_{440}=0$, parametrised by $e_2=2v^2$, $e_3=v^4/(v+1)$, on which $\chi(\disc g)=\chi(v(v+4))$ (contribution $-1-\eta$). Total $3+\eta$. \emph{Slice $e_1=0$.} For fixed $e_2\ne0$ the sum is $-\eta-\chi(e_2)-\chi(2e_2)-1$, whence $-(q-1)(1+\eta)$.\end{proof}

\begin{proposition}\label{P15} $T_3^\chi=(q-1)a_k$.\end{proposition}
\begin{proof} \emph{Slice $e_1=0$.} $G_3(0,e_2,e_3)=-e_2e_3^2(e_2^6+e_3^4)$. With $e_3=me_2$ and $e_2=m^2s$, each $m\ne0$ gives $\sum_s\chi(-(s^3+s))=-a_E$: the slice gives $-(q-1)a_E$.

\emph{Slice $e_1=1$: $A_1=a_k+a_E$.} (a) On the conics $C_\lambda:\ e_3(1+2e_2)+\lambda e_2(e_2+e_3)=0$, i.e.\ $e_3=-\lambda x^2/(1+(\lambda+2)x)$ with $x=e_2$,
\[ G_3\big|_{C_\lambda}=\frac{2\lambda x^8(x+3)^4c_\lambda(x)}{(1+(\lambda+2)x)^6},\quad c_\lambda=((\lambda+3)x+1)((\lambda+2)^2x+\lambda+4)((\lambda+2)^2x+2\lambda^2+\lambda+2). \]
(b) The points not covered, or covered more than once, lie on the lines $e_2=0$, $e_3=-e_2$, $e_2=2$ (sums $-1-\eta$, $-1-\eta$, $-\eta$); the pointwise corrections in $\lambda$ are at $x=0$, $x=2$, $x=-1/(\lambda+2)$, and at the degenerate conic $\lambda=3$; one uses $2\lambda^2+\lambda+2=2(\lambda+4)^2$. This gives exactly $A_1=\sum_{\lambda\in\F_q}S(\lambda)-1-\eta q$ with $S(\lambda)=\sum_x\chi(2\lambda c_\lambda(x))$.
(c) For $\lambda\ne3$, $y^2=2\lambda c_\lambda(x)$ is isomorphic over $\F_q$ to the fibre of the elliptic surface
\[ \mathcal S_3:\ Y^2=3\lambda(X-(\lambda+2)^2)(X-(\lambda+3)(\lambda+4))(X-2(\lambda+3)(\lambda+4)^2), \]
whose fibre at $\lambda=3$ is $E_0$ (while $S(3)=0$). Tate's algorithm \cite{Si} gives Table \ref{tabfib}: $\mathcal S_3$ is a K3 surface (Euler number $24$), its $j$-invariant is not constant, and the ramification is tame. By the Grothendieck--Ogg--Shafarevich formula, $W_3=H^1(\PP^1,j_*R^1)$ has rank $2\cdot5-4-3=3$ and is pure of weight $2$, and by the Grothendieck--Lefschetz trace formula \cite{Mi} $\Phi(k):=\sum_{v\in\PP^1(\F_q)}\tau_v=-\operatorname{tr}(\mathrm{Frob}\mid W_3)$, where $\tau_v$ is the trace at the fibre $v$. The exact values $\Phi(1),\Phi(2),\Phi(3)=3,21,267$ determine, by Newton's identities, the characteristic polynomial $(x^2-2x+25)(x+5)$ of Frobenius on $W_3$. Hence $\Phi=-a_k-(-5)^k$ for all $k$ (checks: $\Phi(4),\Phi(5)=-1491,-2157$). As $\sum_{\F_q}S(\lambda)=-\Phi+\tau_\infty+a_E=-\Phi+1+a_E$, we get $A_1=a_k+(-5)^k+a_E-\eta q=a_k+a_E$.

So $T_3^\chi=(q-1)(a_k+a_E)-(q-1)a_E$.\end{proof}

\begin{table}[h]\centering\footnotesize
\caption{Singular fibres (Tate's algorithm at all geometric places; no other bad places).}\label{tabfib}
\begin{tabular}{llll}\hline
place & $\mathcal S_3$ & $\mathcal S_4$ & $\mathcal U_4$\\\hline
$0$ & $I_0^*$, $\tau=0$ & $I_0^*$, $\tau=0$ & $I_2$ non-split, $\tau=\eta$\\
$1$ & $I_2$ non-split, $\tau=\eta$ & $I_4$ split, $\tau=1$ & $I_4$ non-split, $\tau=\eta$\\
$2$ & $I_2$ split, $\tau=1$ & $I_6$ non-split, $\tau=\eta$ & smooth, $E_0$, $\tau=a_E$\\
$3$ & smooth, $E_0$, $\tau=a_E$ & $I_2^*$, $\tau=0$ & $I_4$ (reduced), non-split, $\tau=\eta$\\
$4$ & $I_4^*$, $\tau=0$ & $I_2^*$, $\tau=0$ & $I_2$ non-split, $\tau=\eta$\\
$\infty$ & $I_4$ split, $\tau=1$ & $I_4$ split, $\tau=1$ & smooth, $\tau=a_E$\\\hline
Euler number, rank $W$ & $24$, $3$ & $36$, $5$ & $12$ (rational), $0$\\\hline
\end{tabular}
\end{table}

\subsection{The quartic block}
For $g=t^4-e_1t^3+e_2t^2-e_3t+e_4$ the condition $g\mid f$ is linear in $(\beta,\alpha,\delta)$, and it is solvable if and only if $Z(e)=0$, where
\begin{multline*}
Z=-2e_1^4e_3e_4^2-e_1^3e_2^2e_4^2-2e_1^3e_2e_3^2e_4-e_1^3e_3^4+2e_1^3e_4^3+2e_1^2e_2e_3e_4^2\\
+e_1^2e_3^3e_4+2e_1e_2^3e_4^2-e_1e_2^2e_3^2e_4+2e_1e_2e_3^4+2e_1e_2e_4^3-2e_1e_3^2e_4^2\\
+e_2^2e_3e_4^2+2e_2e_3^3e_4-e_3^5+e_3e_4^3.
\end{multline*}
If $d:=-e_1^2e_4+2e_1e_2e_3-e_2^3+e_2e_4-e_3^2\ne0$ the solution is unique, with $\delta=N/d$ and
\begin{multline*} N=-e_1^4e_4^3+2e_1^3e_2e_3e_4^2-e_1^3e_3^3e_4+e_1^2e_2e_4^3+e_1^2e_3^2e_4^2\\+e_1e_2^2e_3e_4^2+2e_1e_2e_3^3e_4-e_1e_3e_4^3+e_2^2e_4^3+e_2e_3^2e_4^2-e_3^4e_4. \end{multline*}
$\beta\ne0$ is automatic: if $\beta=0$, $f=(t^5-r_1)(t^5-r_2)$ has only two distinct roots.

\begin{lemma}\label{L16} Points with $Z=0$, $d=0$ and $\disc g\ne0$ do not contribute.\end{lemma}
\begin{proof} In the roots, $d=4\prod_{\text{pairings}}\bigl(e_2+2(x_ix_j+x_kx_l)\bigr)$. On the factor of the pairing $\{14\}\{23\}$, $x_4=-(x_1x_2+x_1x_3+3x_2x_3)/(3x_1+x_2+x_3)$ (if $3x_1+x_2+x_3=0$ the factor forces $x_2=x_3$). Substituting into $s_{7440}=\det[x^{10},x^6,x^5,1]/V$ gives
\[ s_{7440}\big|=2(x_1+x_2+3x_3)(x_1+3x_2+x_3)\,s_{440}(x_1,x_2,x_3)\,(x_1-x_2)^4(x_1-x_3)^4(x_2-x_3)^4. \]
Either $s_{440}(x_1,x_2,x_3)=0$, and there is no solution since $\beta s_{440}=-V^4\ne0$, or a factor of $h_3(x_1,x_2,x_3)$ vanishes, and then $\delta=-e_3^5h_3/s_{440}=0$. The other pairings follow by symmetry.\end{proof}

\noindent Hence $T_4^\chi=\sum_{Z=0,\,d\ne0}\chi(D_4Nd)$ and $T_4^1=\sum_{Z=0,\,dN\ne0}\chi(D_4)$, with $D_4=\disc g$.

\noindent\textbf{Geometry of $Z_1=\{Z=0,\ e_1=1\}$.} $Z_1$ contains the double line $\{e_3=e_4=0\}$. The plane $e_4=me_3$ meets $Z_1$ in this line and a plane cubic $R_m$; for $m\notin\{0,1\}$, $R_m$ has a unique singular point $N_m=(2m-1,m)$. The lines $e_2=2m-1+su$, $e_3=m+u$ meet $R_m$ again at $u=-A_2/A_3$ with
$A_2=3(m+4)Q_t$, $Q_t=m^2s^2+2m^2s+2m^2+2ms+m+1$, $A_3=2(m^2s^3+3m^2s^2+2ms^2+ms+s+2)$. Put $x=m(s+3)$, $y=ms$. For $m=1$, $R_1$ splits into the line $e_2=e_3$ and a conic with a cusp at the origin.

\begin{proposition}\label{P17} $T_4^\chi=(q-1)(2a_k+\eta)$.\end{proposition}
\begin{proof} \emph{Slice $e_1=1$.} Put
\[ B=x(x+4y+2)(xy+3x+3y)(x^2y+2x^2+4xy^2+2xy+3y+4)(xy^2+2xy+4x+2y), \]
and $P=\sum_{(x,y)\in\F_q^2}\chi(B)$.
(I) $Q_1:=\sum_{Z_1,d\ne0}\chi(D_4Nd)=P-1-q-\eta q$. On the good set ($m\notin\{0,1\}$, $x\notin\{1,4\}$, $Q_tA_3\ne0$) the map to $(m,s)$ is bijective and $\chi(D_4Nd)=\chi(B)$. The other loci contribute:
\begin{center}\footnotesize
\begin{tabular}{lc}\hline
locus & contribution\\\hline
$e_3=0$: $e_4=-e_2^2(2e_2-1)/(2(1+e_2))$, $\chi((v+3)(v+1))$ & $-2-\eta$\\
verticals: third point $(3+3m,m,m^2)$, $\chi((m+3)(m+4))$ & $-1-\eta$\\
$m=1$: conic ($\chi(2(r+3))$) and line $(v,v,v)$ ($\chi(2(v+4))$) & $-1-2\eta$\\
double points $N_m$, and $m=0$ & $0$\\
plane, $x=y$: $\chi(3m(m+1))$ & $\eta$\\
plane, $x\in\{1,4\}$ & $-(q-2)(1+\eta)$\\
plane, conic $Q_t$: $y=-(x^2+4x+2)/x$, $\chi(x(x+1))$ & $1+\eta$\\
plane, $A_3=0$ and $m=1$ & $0$ ($B=0$)\\\hline
\end{tabular}
\end{center}
(II) $P=-\sum_{\lambda\in\F_q}a_\lambda+q-S_Q+\eta$. The conics through the four quadruple points $(0{:}1{:}0)$, $(1{:}0{:}0)$, $(1{:}1{:}4)$, $(1{:}3{:}1)$ of $B=0$ form the pencil $\lambda=-(1+xy+2y)/(3+x+2y)$, on whose members $\chi(B)=\chi(P_\lambda(x))$ with
\begin{multline*} P_\lambda=(\lambda+2)x(x+3\lambda)\bigl((\lambda+3)x+3\lambda^2+3\lambda\bigr)\\ \cdot\bigl((\lambda^2+3\lambda+4)x+2\lambda^2+\lambda+4\bigr). \end{multline*}
The M\"obius map $y\leftrightarrow\lambda$ is bijective for $x\notin\{1,4\}$; the corrections, all in closed form, are $-\eta(q-2)$, $1+\eta$, $2+\eta$, $-2-\eta$, $q-1$, $\eta(q-2)$ and $-\sum_\lambda\chi(\mathrm{lead}_\lambda)$, with $\mathrm{lead}_\lambda=(\lambda+2)(\lambda+3)\cdot$ $(\lambda^2+3\lambda+4)$; by $\lambda=t+1$, $\sum_\lambda\chi(\mathrm{lead}_\lambda)=S_Q$. Fibrewise, $\sum_x\chi(P_\lambda(x))=-a_\lambda-$ $\chi(\mathrm{lead}_\lambda)$ for every $\lambda\in\F_q$, where $a_\lambda$ is the trace of the fibre of
\begin{multline*} \mathcal S_4:\ Y^2=\lambda(\lambda+1)(\lambda+2)\,(X-(\lambda+1)(\lambda+2))\\ \cdot(X-(\lambda+2)(\lambda+3))(X+\lambda(\lambda^2+3\lambda+4)). \end{multline*}
(III) By Table \ref{tabfib}, $W_4$ has rank $2\cdot6-4-3=5$. The exact values $\Phi(1),\dots,\Phi(5)$, namely $1$, $67$, $409$, $-2357$, $-7439$, determine the characteristic polynomial $(x^2-2x+25)^2(x+5)$ (check at $k=6$: $\sum a_\lambda=6546$). Hence $\Phi=-2a_k-(-5)^k$ and $\sum_{\F_q}a_\lambda=\Phi-\tau_\infty$, which is $-2a_k-(-5)^k-1$. Together, $Q_1=2a_k+\eta-S_Q$.

\emph{Slice $e_1=0$: $Q_0=(q-1)S_Q$.} The set $\{Z=0,e_1=0\}$ is the union of $\{e_3=0\}$ and $\{e_2^2e_4^2+2e_2e_3^2e_4-e_3^4+e_4^3=0\}$. The second factor is the cone over the nodal cubic $u^2+2uv-v^2+u^3=0$ ($u=e_4/e_2^2$, $v=e_3^2/e_2^3$), parametrised by $(t,w)\mapsto(t\alpha_tw^2,(t\alpha_t)^2w^3,\alpha_t(t\alpha_t)^2w^4)$ with $\alpha_t=t^2-2t-1$. The part $e_2e_3\ne0$ gives $(q-1)\sum_{t\notin\{0,2,3\}}\chi((t+2)(t+3)\alpha_t)=(q-1)(S_Q-1)$; $e_3=0$ gives $0$; $e_2=0$ (points $(0,r^3,r^4)$) gives $q-1$.

So $T_4^\chi=(q-1)(2a_k+\eta-S_Q)+(q-1)S_Q$.\end{proof}

\begin{proposition}\label{P18} $T_4^1=(q-1)(2+\eta)$.\end{proposition}
\begin{proof} \emph{Slice $e_1=1$.} Put $B_u=2(x+4)(x+4y+2)(xy+3x+3y)(xy^2+2xy+4x+2y)$ and $P_u=\sum\chi(B_u)$.
(I$_u$) $U_1:=\sum_{Z_1,dN\ne0}\chi(D_4)=P_u-a_E+\eta-\eta q+4$, by the same decomposition:
\begin{center}\footnotesize
\begin{tabular}{lc}\hline
locus & contribution\\\hline
$e_3=0$: $\chi(3(v+1)(v+2)(v+3))$, a cubic isomorphic to $E_0$ & $-a_E-\eta$\\
verticals & $-2$\\
$m=1$ & $-3\eta$\\
plane, $x=y$ & $2$\\
plane, $x\in\{1,4\}$ & $-\eta(q-2)$\\
plane, conic $Q_t$ & $1+\eta$\\
line $x=0$ (where $\delta=0$) & $1$\\
nodal cubic $x^2y+2x^2+4xy^2+2xy+3y+4=0$ ($d=0$), node $(4,4)$ & $2+2\eta$\\\hline
\end{tabular}
\end{center}
(II$_u$) $P_u=a_E+\eta+a_L+\eta q$. Fibre by the lines $y=$ const. The polynomial $B_u$ has degree $4$ in $x$, with roots $1$, $y+3$, $2y/(y+3)$, $3y/(y^2+2y+4)$; for $y\ne3$, $\sum_x\chi(B_u)=-a_y-\chi(2(y+3)(y^2+2y+4))$, and at $y=3$, $B_u=8(x+4)^4$ and the sum is $\eta(q-1)$. Here $a_y$ is the trace of the fibre of
\[ \mathcal U_4:\ Y^2=2(y+2)(X-(y+2)^2)(X-(y+2)^2(y+3))(X+(y+2)(y^2+2y+4)), \]
a rational elliptic surface (Table \ref{tabfib}), so $W=0$; with $\tau_3=\eta$ and $\tau_\infty=a_E$, $\sum_{\F_q}a_y=-a_E-\eta$. Finally $\sum_y\chi(2(y+3)(y^2+2y+4))=-a_L$. Hence $U_1=a_L+2\eta+4$.

\emph{Slice $e_1=0$: $U_0=-(q-1)(2+\eta+a_L)$.} With the same parametrisation: $e_2e_3\ne0$ gives $(q-1)\sum_{t\notin\{0,2,3\}}\chi(t(t+2)(t^2+3t+4))=(q-1)(-1-a_U-\eta)$; $e_3=0$ gives $-2(q-1)$; $e_2=0$ gives $q-1$. The curve $y^2=t(t+2)(t^2+3t+4)$ has trace $0$ over $\F_5$, so it is supersingular with Frobenius polynomial $x^2+5$, like the curve defining $a_L$; hence $a_U=a_L$.

So $T_4^1=(q-1)(a_L+2\eta+4)-(q-1)(2+\eta+a_L)$.\end{proof}

\noindent The identities (R) are established, which proves Theorems \ref{T13} and \ref{T12}. \qed

\section{Complements for $p=5$ and $p=7$}\label{Scompl}
\subsection{The unsigned cubic count}
Let $q=5^k$, $\nu$ a non-square, $\epsilon=\nu^{1/5}$ (a non-square) and $\gamma(x)=x^5+\nu x^{-5}=(x+\epsilon/x)^5$, as in the proof of Theorem \ref{T10}. Let $U_3$ be the number of pairs $(f,g)$ with $f$ in the slice of $\nu$ and $g$ a monic cubic divisor of $f$.

\begin{theorem}\label{T19} $U_3=q^2-3q+2$.\end{theorem}
\begin{proof} For a monic cubic $g$ with $g(0)\ne0$ and squarefree, $g\mid f$ for some $(\beta,\alpha)$ iff the residue of $\gamma$ modulo $g$ has degree $\le1$, the pair is then unique and $\beta\ne0$ (as in the proof of Theorem \ref{T10}, three roots cannot share a value of $\gamma$, whose fibres on $\F_q^\times$ are $\{x,\epsilon/x\}$ with $x\ne\epsilon/x$). The $t^2$-coefficient of this residue is the divided difference $[x_1,x_2,x_3]\gamma$, and $e_3^5[x_1,x_2,x_3]\gamma=F:=e_3^5h_3+\nu s_{440}$ (checked symbolically). Let $S=\{(e_1,e_2,e_3)\in\F_q^2\times\F_q^\times:F=0\}$. By continuity of divided differences and since the first four Hasse derivatives of $\gamma$ vanish, the non-squarefree points of $S$ are exactly $(t-r)^3$ and $(t-r)^2(t-\epsilon/r)$, $r\in\F_q^\times$: $2(q-1)$ points.

The substitution $c\cdot(e_1,e_2,e_3)=(ce_1,c^2e_2,c^3e_3)$ gives $F(c\cdot e)=c^8(c^{10}e_3^5h_3+\nu s_{440})$, so, with $Z=\#\{h_3=s_{440}=0\}$ in $\mathcal T=\F_q^2\times\F_q^\times$,
\[ (q-1)\#S=(q-1)Z+\sum_{e\in\mathcal T,\ h_3s_{440}\ne0}\bigl(1-\chi(e_3h_3s_{440})\bigr). \]
In $\mathcal T$: $\#\{h_3=0\}=(q-1)^2$ ($e_3=e_1(2e_2-e_1^2)$); $\#\{s_{440}=0\}=q(q-1)$ (as a quadratic in $e_1$, $s_{440}$ has leading coefficient $e_3^2$ and discriminant $2e_2e_3^4$); and $Z=q-1$ (on $h_3=0$, with $w=2e_2-e_1^2$, $s_{440}=(w+2e_1^2)^4$).

It remains to show $X:=\sum_{\mathcal T}\chi(e_3h_3s_{440})=q-1$. The character has weight $14$, so $X=(q-1)X_1+X_0$ (slices $e_1=1,0$). For $e_1=0$, $\chi(e_3h_3s_{440})=\chi(e_2)\chi(e_2^3+2e_3^2)$ and $X_0=-(q-1)$. For $e_1=1$: the terms $e_2=0$ give $-1$; for $e_2=w\ne0$ put $e_3=w^2s$; as $1-3s+s^2=(s+1)^2$, the summand is $\chi(s(sw^2-2w+1)((s+1)^2+2s^2w))$, whose terms $w=0$ sum to $-1$. After $s\mapsto1/s$ the summand becomes $\chi(G)$, $G=(w^2-2ws+s)((s+1)^2+2w)$, and the terms $s=0$ add up to $-1$; so $X_1=1+\sum\chi(G)$. With $m=(s+1)^2+2w$ and $n=s^2-s$, $4G=m((m-n-1)^2+n)$ and $\#\{s:s^2-s=n\}=1+\chi(1-n)$; the quadratic $n^2+(3-2m)n+(m-1)^2$ has discriminant $m$, so the part of weight $1$ vanishes, and with $n'=1-n$ it remains $\sum_{n',m}\chi(n')\chi(m)\chi((n'+m)^2+m)$. The terms with $p_0:=n'+m=0$ contribute $0$; for $p_0\ne0$ put $m=p_0^2t$, and since $\sum_{p_0}\chi(p_0-tp_0^2)=-\chi(t)$ for $t\ne0$, the sum equals $-\sum_{t\ne0}\chi(1+t)=1$. Hence $\sum\chi(G)=1$, $X_1=2$, $X=q-1$.

Finally $\#\{e\in\mathcal T:h_3s_{440}\ne0\}=(q-1)(q^2-2q+2)$, so $\#S=Z+((q-1)(q^2-2q+2)-X)/(q-1)=q(q-1)$ and $U_3=q(q-1)-2(q-1)$.\end{proof}

\noindent The analogous unsigned quartic count $U_4=q^2-3q$ is equivalent to a character-sum identity over the locus where $(e_1^2-e_2,h_3)$ and $(B_1,B_2)$ are proportional, with $B_1=e_4^4h_4(1/x)$ and $B_2=e_4^4h_3(1/x)$; it holds for $q=5,25,125$ and we have not proved it.

\subsection{A Kloosterman form}
For $m\ge1$ put $Q=q^m$ and $T'(m)=\sum_{\beta\ne0,\alpha}\#\{x\in\F_Q:\ t^{10}+\beta t^6+\alpha t^5+\nu=0\text{ at }x\}$.
\begin{corollary}\label{C20} For $q=5^k$ and $\nu$ a non-square, $T'(10)-T'(5)=3q^2-2q-1$.\end{corollary}
\begin{proof} $T'(1)=E_1(\nu)=(q-1)^2$. The Frobenius-stable pairs $\{x,x^q\}\subset\F_{q^2}\smallsetminus\F_q$ lie on exactly one line, which is a member unless $x^{q+1}=\epsilon$ ($q+1$ values of $x$, since $\epsilon$ is a non-square); hence $T'(2)=(q-1)^2+(q^2-q)-(q+1)=2q^2-4q$. M\"obius inversion over the divisors of $10$ gives $S_q(\nu)=\frac1{10}(T'(10)-T'(5)-T'(2)+T'(1))$, and $S_q(\nu)=q^2/5$ by Theorem \ref{T12} and the proof of Corollary \ref{C11}.\end{proof}
\noindent Detecting membership of $\F_q$ with additive characters, one finds $q^{m-1}T'(m)=(q-1)(Q-1)+qA_m-B_m$, where $A_m=\sum_{\mu}\sum_{y}\psi(y+\epsilon\mu^2/y)$ over $\mu\ne0$, $\operatorname{Tr}_{\F_Q/\F_q}\mu=0$, and $y\ne0$, $\operatorname{Tr}_{\F_Q/\F_q}(\mu^4y)=0$, $\psi$ is a non-trivial additive character of $\F_Q$ factoring through the absolute trace, and $B_m=Q+1$ for $m$ even, $1-Q/q$ for $m$ odd. Corollary \ref{C20} is then the Kloosterman-type identity $A_{10}-q^5A_5=3q^{10}-q^9-q^5+1$ (verified directly for $q=5$).

\subsection{The case $p=7$}
For $p=7$ write $q=7^k$, $\eta=(-1)^k$, $c=\chi(-\delta)$, and $\Sigma_i(\delta)=\sum_{j\le i}(-1)^{i-j}E_j(\delta)$ (the trace on the $i$-th exterior power of the reduced permutation representation). The method of Section \ref{S5} proves
\[ \Sigma_3=4+\eta\ (c=1),\qquad \Sigma_3=-2q+2-\eta\ (c=-1) \]
for every $k$. By Cramer's rule modulo $7$, $\beta s_{660}=-V^6$ and $\delta s_{660}=-e_3^7h_5$, with $h_5$ a product of five linear forms; the twisted slice $e_1=1$ is handled by a pencil of conics whose elliptic surface is a K3 surface with $W$ of rank $2$ and Frobenius eigenvalues $7,-7$, and the untwisted slices reduce to a rational curve whose poles lie in $\F_{49}$. The analogue of Lemma \ref{L16} also holds: up to a constant, $d=\prod_{a\in\F_7\smallsetminus\{0,-1\}}(y_{12}+ay_{13}-(1+a)y_{14})$ with $y_{ij}=x_ix_j+x_kx_l$. The quartic part is open: for $q=7,49,343,2401$ we find $\Sigma_4=\Sigma_3-1$ for $c=-1$ and $\Sigma_4=11+3\eta$ for $c=1$, and we expect this for all $k$.

\section{Numerical data}\label{Sdata}
Table \ref{tab} gives $N_q(d)$ for some $q$ and $d$, and the ratio $\rho=d\,N_q(d)/|\W_d|$, which is $1$ in
Conjecture \ref{Cj}. All values were obtained with a program in C (ancillary file \texttt{wilson\_count.c}), by exhaustive enumeration
of $\W_d$ and an irreducibility test; sixteen of them, with $q\le9$, are recomputed by the ancillary Python file.
The values for $d=6$ and $q=3,9,27,81$ agree with Theorem \ref{T9}.

\begin{table}[h]
\caption{Number $N_q(d)$ of monic Wilson primes of degree $d$ and $\rho=dN_q(d)/|\W_d|$.}\label{tab}
\small
\begin{tabular}[t]{rrrrr}
$q$&$d$&$n$&$N_q(d)$&$\rho$\\\hline
3&3&1&2&0.6667\\
3&4&1&6&0.8889\\
3&6&2&15&1.1111\\
3&7&2&24&0.6914\\
3&9&3&78&0.9630\\
3&10&3&240&1.0974\\
3&12&4&472&0.8633\\
3&13&4&1680&1.1096\\
3&15&5&3888&0.9877\\
3&16&5&11070&0.9998\\
3&18&6&30537&1.0343\\
3&19&6&80808&0.9630\\
3&21&7&227872&1.0005\\
3&22&7&649572&0.9959\\
3&24&8&1774200&0.9892\\
9&3&1&24&0.8889\\
9&4&1&180&0.9877\\
9&6&2&972&0.8889\\
9&7&2&9360&1.1096
\end{tabular}\quad
\begin{tabular}[t]{rrrrr}
$q$&$d$&$n$&$N_q(d)$&$\rho$\\\hline
9&9&3&58968&0.9986\\
9&10&3&472464&0.9878\\
27&3&1&234&0.9630\\
27&4&1&4914&0.9986\\
27&6&2&91611&1.0343\\
27&7&2&1974024&0.9630\\
81&4&1&132840&0.9998\\
81&6&2&7085880&0.9877\\
5&5&1&4&0.8000\\
5&6&1&20&0.9600\\
5&10&2&50&0.8000\\
5&11&2&360&1.2672\\
5&15&3&1080&1.0368\\
5&16&3&4830&0.9892\\
5&20&4&18810&0.9631\\
5&21&4&98000&1.0537\\
5&25&5&388660&0.9950\\
5&26&5&1869960&0.9957\\
25&5&1&120&0.9600
\end{tabular}\quad
\begin{tabular}[t]{rrrrr}
$q$&$d$&$n$&$N_q(d)$&$\rho$\\\hline
25&6&1&2600&0.9984\\
25&10&2&37500&0.9600\\
125&10&2&24218750&0.9920\\
7&7&1&6&0.8571\\
7&8&1&84&1.9592\\
7&14&2&147&0.8571\\
7&15&2&672&0.5998\\
7&21&3&5572&0.9946\\
7&22&3&39480&1.0547\\
7&28&4&201768&0.9800\\
49&7&1&336&0.9796\\
49&8&1&29400&1.9992\\
49&14&2&436296&1.0596\\
11&11&1&10&0.9091\\
11&12&1&220&1.9835\\
11&22&2&1155&1.7355\\
13&13&1&12&0.9231\\
13&14&1&468&2.9822\\
13&26&2&1170&1.0651
\end{tabular}
\end{table}

The rows with $n=1$ follow Theorem \ref{T6}. For $n=2$ and $p=3$ the values $\rho$ for $q=3,9,27,81$ illustrate
Corollary \ref{C8}. For $q=3$ and $n$ even the deviation of $\rho$ from $1$ has the size $q^{-n/2}$ of the bias in
Corollary \ref{C3}.

\begin{remark}
The exact program \texttt{level2.c} (ancillary) counts $N_q(2p)$ through normal forms: as in Lemma \ref{L11},
a translation kills the coefficient of $t$ (if $\beta\ne0$) or of $t^p$ (if $\beta=0$), and for $\beta\ne0$ a
scaling of $t$ reduces $\beta$ to representatives of $\F_q^\times$ modulo $(p-1)$-th powers, each with weight
$(q-1)/(p-1)$. For $p=3$ it gives $N_q(6)=972$, $7085880$, $583502535$, $47007019332$, $3814540540371$, $308789626552560$ for
$q=9,81,243,729,2187,6561$,
as Theorem \ref{T9} predicts. For $p=5$ and $q=3125$ the exhaustive count of one slice by the ancillary program \texttt{slice5.c}
gives $S_q(\nu)=1953125=q^2/5$, hence $N_{3125}(10)=q^3(q-1)/10$ by the argument before Corollary \ref{C11}. Writing $2p\,N_q(2p)=q^2(q-1)(q+c)$, the computed
values are: $c=0$ for $q=5,25,125,625$ (for $q=625$, $N_q(10)=15234375000$); $c=0,4,0$ for $q=7,49,343$ (for
$q=343$, $N_q(14)=985780971$); $c=10,2,-3,-2,1,-4,2$ for $q=11,13,17,19,23,29,31$ (with $N_q(2p)=1904$, $2907$,
$6072$, $10150$, $15345$ for $q=17,19,23,29,31$); but $c=-84/11$ for $q=121$ ($N_{121}(22)=9053220$) and $c=24/13$
for $q=169$ ($N_{169}(26)=31529316$). So $c$ is not always an integer. For $p=5$, $c=0$ for every $q=5^k$ by Theorem \ref{T12}. For $p\ge7$ the deviations come from the terms $E_j$, $j\ge3$, of
Theorem \ref{T10}; they do not appear to be polynomial in $q$.
\end{remark}

\end{document}